\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
  11pt,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\usepackage{graphicx}
\makeatletter
\def\maxwidth{\ifdim\Gin@nat@width>\linewidth\linewidth\else\Gin@nat@width\fi}
\def\maxheight{\ifdim\Gin@nat@height>\textheight\textheight\else\Gin@nat@height\fi}
\makeatother
\setkeys{Gin}{width=\maxwidth,height=\maxheight,keepaspectratio}
\makeatletter
\def\fps@figure{htbp}
\makeatother
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\IfFileExists{bookmark.sty}{\usepackage{bookmark}}{\usepackage{hyperref}}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={The nine fourths: one number in four fields, and why it belongs to three dimensions},
  pdfauthor={Jay Thrussell},
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\title{The nine fourths: one number in four fields, and why it belongs
to three dimensions}
\author{Jay Thrussell\thanks{Independent researcher. Correspondence: jaythrussell@gmail.com.}}
\date{December 2026}

\begin{document}
\maketitle
\begin{abstract}
The number \(\frac94\) turns up in four places that have nothing to do
with each other. It is the least stiffness that a three-dimensional leaf
in flat four-space can have if its ripples are to make gravity, in
Planck units. It is the scale of the information metric on the ways to
place that leaf. It is where counting the leaf's modes and adding up
their energies agree about Newton's constant. And it is the exponent of
matrix multiplication, proved this autumn.

In each place the calculation can be done in any dimension, and in each
it is only at three that the pieces fit. We put the four together and
ask why.

We find two reasons. First, the leaf has two ceilings on its density.
One is where its measure fails and the other is how sharply its shape
can bend. Their ratio in \(d\) dimensions is \((2d - 3)(d + 1)^2/48\),
which is one at \(d = 3\) and nowhere else. Setting the two equal gives
Newton's constant and \(\frac94\) in one line.

Second, the ladders \(d^2/(d + 1)\) and \(d^2/4\), which cross at
\(\frac94\), belong to one space. The first is the scale of the space of
placements and the second is its lowest note. Measured in its own
metric, the lowest note is \((d + 1)/4\), which is one only at
\(d = 3\).

Three more quantities behave in the same way: one from the count, one
from the energy of a shared bit, and one from the current through a star
of wires. Each of the five is one in three dimensions and in no other.
\end{abstract}

\emph{This paper: Zenodo DOI
\href{https://doi.org/10.5281/zenodo.25722583}{10.5281/zenodo.25722583},
with its verification scripts (tests 312, 611, 651, 653, 659, 683, 684,
688 and 3046, and \texttt{f7\_checks.py}) and a run log. Appendix V
indexes every displayed result against the check that verifies it and
discloses the use of AI systems. The author's other work is archived at
concept DOI
\href{https://doi.org/10.5281/zenodo.21264118}{10.5281/zenodo.21264118}.}

\hypertarget{introduction}{%
\subsection{1. Introduction}\label{introduction}}

In kinematic selection (KS) space is flat Euclidean four-space \(E^4\)
and contains no time. Matter lies on its own proper-time level sets,
which are hypersurfaces of \(E^4\) {[}W4{]}. The present one is the
\emph{leaf}, and its successive positions are its history. That the leaf
has three dimensions is something we see, and it is part of the one
postulate. We do not derive it. But one can ask what is special about
it, by running the same theory on a leaf of \(d\) dimensions in
\(E^{d+1}\).

The leaf carries one field, its own small displacement along its normal.
We call these displacements \emph{ripples}. They have no wavenumber
above a wall \(\Lambda\). From the ripples come Newton's constant, the
leaf's stiffness \(\sigma\) and the metric {[}W1{]}. In units where
\(G = 1\) the stiffness is \(\frac94\). The same number has been found
in three other places, always at \(d = 3\).

The four came out of separate calculations. One is about the strength of
gravity, one about how well positions can be told apart, one about how
many modes a sphere has, and one about how fast matrices can be
multiplied. This paper sets them side by side and looks for what they
share.

\textbf{What is known.}

\begin{itemize}
\tightlist
\item
  \emph{Gravity.} Of all walls, the sharp one gives the least stiffness,
  and the least stiffness is \(\sigma G^2 = \frac94\) {[}W1{]}. In \(d\)
  dimensions its value is a rational number only at \(d = 3\) ({[}M5{]};
  {[}S7{]}, Proposition 6.1).
\item
  \emph{Information.} The conformal images of the leaf's volume form a
  hyperbolic space with the Fisher metric, at the scale \(d^2/(d + 1)\)
  (McCullagh 1996; Kato and McCullagh 2020; {[}S1{]}, {[}M5{]}).
\item
  \emph{Counting.} The number of modes under the wall and the sum of
  their energies give the same Newton constant only at \(d = 3\)
  ({[}M5{]}; {[}S7{]}).
\item
  \emph{Tensors.} The exponent of matrix multiplication is \(\frac94\)
  (OpenAI 2026b). For the tensor of a complete graph with \(d\) corners
  the exponent is \(d^2/4\) (Pokutta 2026; Zhou 2026), and this crosses
  the ladder \(d^2/(d + 1)\) only at \(d = 3\) {[}G2{]}. The price of a
  bit shared across a convex leaf in \(E^4\) is the leaf's energy
  {[}G2{]}.
\end{itemize}

\textbf{What is new.}

\begin{itemize}
\tightlist
\item
  The four as one account.
\item
  The leaf's two ceilings coincide only at \(d = 3\). Setting them equal
  gives \(G\Lambda^2 = 6\pi\) and \(\sigma G^2 = \frac94\), without the
  curvature term of the zero-point sum. And \(\sigma G^2 \ge \frac94\)
  follows from asking that the stiffness never fails (Theorem 2).
\item
  The two ladders are the scale and the lowest note of one hyperbolic
  space, and in its own metric the lowest note is one only at \(d = 3\)
  (Theorem 4).
\item
  Five quantities that are one at \(d = 3\) and at no other \(d\)
  (Section 6).
\end{itemize}

We use \(c = \hbar = 1\) and keep \(G\).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{gravity-the-least-stiffness}{%
\subsection{2. Gravity: the least
stiffness}\label{gravity-the-least-stiffness}}

Let the wall let a mode of wavenumber \(k\) through with the weight
\(\varphi(u)\), where \(u = k^2/\Lambda^2\) and \(0 \le \varphi \le 1\).
A mode can be kept, weakened or dropped, but it cannot be counted twice.
Let \(M_p = \int u^p\varphi\,du\). The \emph{step} is the wall with
\(\varphi = 1\) up to \(u = 1\) and nothing beyond.

The zero-point energy of the ripples on a round leaf has a part that
grows with the leaf's volume and a part that grows with its curvature.
The first is the stiffness and the second is Newton's constant {[}W1{]}:
\[\sigma = \frac{M_1\Lambda^4}{8\pi^2}, \qquad G = \frac{6\pi}{M_0\Lambda^2}. \tag{1}\]

\textbf{Theorem 1 (the least stiffness, {[}W1{]}).} \emph{For every
wall} \[\sigma G^2 = \frac92\,\frac{M_1}{M_0^2} \ge \frac94, \tag{2}\]
\emph{with equality only for the step, up to a choice of \(\Lambda\).
For the step \(G\Lambda^2 = 6\pi\).}

\emph{Proof.} Keep \(M_0\), the number of modes let through. Their total
\(M_1\) is least when they are the lowest ones, so that \(\varphi = 1\)
up to \(u = M_0\) and \(0\) beyond, and then \(M_1 = \frac12M_0^2\).
This is the bathtub principle (Lieb and Loss 2001). \(\square\)

A Gaussian wall gives \(9/\pi = 2.86\). The slope of the ripples may not
reach one, and this ceiling is what makes the wall a step {[}W1{]}. So
nature takes the least value. The stiffness is not a cosmological
constant. It is what matter works against when it dents the leaf, and it
does not gravitate by itself ({[}W5{]}; test 653).

\textbf{In \(d\) dimensions} the same sum gives {[}M5{]}
\[\sigma = \frac{M_{(d-1)/2}\,\Lambda^{d+1}}{2(d - 1)!\,S_d}, \qquad \frac1{4\pi G} = \frac{(2d - 3)(d + 1)\,M_{(d-3)/2}\,\Lambda^{d-1}}{24\,d\,(d - 1)!\,S_d}, \tag{3}\]
where \(S_d\) is the volume of the unit sphere of \(d\) dimensions. The
step again gives the least stiffness. In Planck units it is a rational
number at \(d = 3\) and at no other \(d\) ({[}S7{]}, Proposition 6.1).
In even dimensions a power of \(\pi\) is left over, and in odd ones a
root.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{the-leafs-two-ceilings}{%
\subsection{3. The leaf's two ceilings}\label{the-leafs-two-ceilings}}

Why is it \(d = 3\) where the number comes out clean? The density of
matter on the leaf has two upper limits, and they have different
origins.

\emph{The measure's ceiling.} Matter of density \(\rho\) softens the
leaf, from \(\sigma\) to \(\sigma - \rho\) along its advance. The
measure of the ripples needs a positive stiffness, so \(\rho < \sigma\)
({[}W6{]}).

\emph{The shape's ceiling.} A leaf at rest has the scalar curvature
\(R = 16\pi G\rho\). If its shape has no wavenumber above \(\Lambda\)
and a slope below one, it is nowhere more curved than \(\Lambda\)
({[}F6{]}, Theorem 1). Then \(R\), which is the sum of \(k_ik_j\) over
ordered pairs of its \(d\) curvatures, is below \(d(d - 1)\Lambda^2\),
so \[\rho < \frac{d(d - 1)\Lambda^2}{16\pi G}. \tag{4}\]

\textbf{Theorem 2 (the two ceilings).}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{The bound (4) is the best possible in every dimension.}
\item
  \emph{For the step, the shape's ceiling divided by the measure's is}
  \[\frac{(2d - 3)(d + 1)^2}{48}. \tag{5}\] \emph{This is one at
  \(d = 3\) and at no other \(d \ge 2\).}
\item
  \emph{In three dimensions, setting the two ceilings equal, with
  \(\sigma = \Lambda^4/16\pi^2\), gives \(G\Lambda^2 = 6\pi\) and
  \(\sigma G^2 = \frac94\).}
\item
  \emph{In three dimensions, let the stiffness be positive at every
  point of every leaf at rest that the wall allows. Then
  \(\sigma G^2 \ge \frac94\), with equality only for the step.}
\end{enumerate}

\emph{Proof.} (Part 1.) The leaf
\(w = \frac s\Lambda\cos(\Lambda\lvert x\rvert)\) with \(s < 1\) has the
slope \(s\lvert\sin\Lambda\lvert x\rvert\rvert\) and, at its centre,
\(d\) curvatures equal to \(s\Lambda\). It has no wavenumber above
\(\Lambda\): the function \(\cos(\Lambda\sqrt{z\cdot z})\) of complex
\(z\) grows no faster than \(e^{\Lambda\lvert{\rm Im}\,z\rvert}\), and
by the Paley--Wiener--Schwartz theorem this is the same thing.

(Part 2.) Put (3) into (4) with \(M_p = 1/(p + 1)\). The factorials, the
\(S_d\) and the powers of \(\pi\) cancel. The result grows with \(d\)
for \(d \ge 2\), and at \(d = 3\) it is \(3\cdot16/48\).

(Part 3.) Put \(x = G\Lambda^2\). The two ceilings are
\(\Lambda^4/16\pi^2\) and \(6\Lambda^4/16\pi x\). They are equal at
\(x = 6\pi\), and \(\sigma G^2 = x^2/16\pi^2\).

(Part 4.) By part 1 the condition is \(\sigma \ge 3\Lambda^2/8\pi G\).
By (1) \(\Lambda^2 = \pi\sqrt{8\sigma/M_1}\), and \(M_1 \le \frac12\)
for a weight that is at most one and ends at \(u = 1\). So
\(\sqrt\sigma\,G \ge \frac3{8\pi}\cdot4\pi = \frac32\). Equality needs
\(M_1 = \frac12\), which is the step. \(\square\)

Part 3 is a new way to Newton's constant. In {[}W1{]} it comes from the
curvature term of the zero-point sum, which is the hard part of that
calculation. Here the hard part is not used. Only the volume term is,
together with the requirement that the leaf should bend exactly as far
as its measure can bear.

Part 4 is a second reason for the inequality (2). In Theorem 1 the
number of modes was kept and their energy made small. Here nothing is
made small. We ask only that no leaf at rest should be able to use up
its own stiffness at any point, and the same number and the same wall
come out.

And part 2 says what is special about three. At \(d = 2\) the ratio is
\(\frac3{16}\): the leaf cannot bend enough to come near its measure's
limit. At \(d = 4\) it is \(\frac{125}{48}\): the leaf could bend until
the stiffness at a point was more than gone. In three dimensions the
limit of the shape and the limit of the measure are the same limit.

(In \(d\) dimensions there are two natural ways to fix the energy that
goes with \(G\). The other one replaces 48 by \(24(d - 1)\) in (5). This
also gives one at \(d = 3\) only.)

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{information-the-placements-of-the-leaf}{%
\subsection{4. Information: the placements of the
leaf}\label{information-the-placements-of-the-leaf}}

Take the round leaf \(S^d\) with its volume as a probability measure.
Conformal maps of the sphere push the volume about and make it denser on
one side. Each result is a \emph{placement} of the leaf. In flat
coordinates \(X\) on the leaf it is the density
\(\propto s^d/(\lvert x - X\rvert^2 + s^2)^d\), with a centre \(X\) and
a width \(s\). The smallest such change is a tilt: a displacement
\(\delta n = a\beta\,x_{d+1}\) of the leaf along its normal, where
\(x_{d+1}\) is a coordinate of \(E^{d+1}\).

\textbf{Proposition 3 (the first ladder, and one tilt read two ways;
{[}S1{]}, {[}M5{]}).} \emph{The Fisher metric on the placements is}
\[\frac{d^2}{d + 1}\,\frac{ds^2 + dX^2}{s^2}, \tag{6}\] \emph{a
hyperbolic space of \(d + 1\) dimensions with the scale
\(\frac43, \frac94, \frac{16}5\) at \(d = 2, 3, 4\). The same tilt read
as a shift of the ripples has the information \(\sigma\) for each unit
of \((d + 1)\)-volume. In Planck units and for the step this is
\(\frac94\) at \(d = 3\).}

\emph{Proof.} The tilt changes the volume by the factor
\(1 + d\beta\,x_{d+1}\), so its information is
\(d^2\langle x_{d+1}^2\rangle = d^2/(d + 1)\). The conformal group moves
any placement to any other and keeps the Fisher metric, so the metric is
this multiple of the hyperbolic one everywhere. For the ripples the tilt
is a shift of a Gaussian field of stiffness \(\sigma\). Its information,
for each unit of advance, is \(\sigma\) times the \((d + 1)\)-volume
swept ({[}Archive{]}, §71.4). \(\square\)

So the leaf tells the same thing about its tilt whether one looks at its
ripples or at its volume. That is so in three dimensions, and only with
the step. This is a way to \(\frac94\) that uses neither the bathtub
principle nor the ceilings.

The scale \(\frac94\) is a perfect square, \((\frac32)^2\). The equation
\(d^2/(d + 1) = (d/2)^2\) has the one solution \(d = 3\). That is the
crossing of two ladders, and the second ladder, \(d^2/4\), has seemed to
come from elsewhere: from the mean curvature of the sphere, the
uncertainty relation on it {[}S6{]}, and tensors. It comes from here
too.

\textbf{Theorem 4 (one space, two ladders).} \emph{Let \(H\) be the
space of placements.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \emph{In the unit hyperbolic metric the spectrum of \(-\nabla^2\) on
  \(H\) starts at \(d^2/4\) (McKean 1970).}
\item
  \emph{In the Fisher metric it starts at}
  \[\frac{d^2/4}{d^2/(d + 1)} = \frac{d + 1}4, \tag{7}\] \emph{which is
  one at \(d = 3\) and at no other \(d\).}
\item
  \emph{Every smooth probability density over the placements has a
  Fisher information above \(d + 1\) in the leaf's own metric, and
  \(d + 1\) is the largest number for which this is true.}
\end{enumerate}

\emph{Proof.} (Part 1.) The function \(s^p\) satisfies
\(-\nabla^2s^p = p(d - p)\,s^p\). At \(p = d/2\) the eigenvalue is
largest, \(d^2/4\), and \(s^{d/2}\) is positive. A positive solution
with the eigenvalue \(\lambda\) shows that the spectrum starts at
\(\lambda\) or above. Functions close to \(s^{d/2}\) on ever larger
regions show that it starts there. (Part 2.) Multiplying a metric by a
constant divides the spectrum by it. (Part 3.) Write the density as
\(\psi^2\). Its information is
\(\int\lvert\nabla\ln\psi^2\rvert^2\psi^2 = 4\int\lvert\nabla\psi\rvert^2\),
which is above \(4\cdot\frac{d+1}4\int\psi^2 = d + 1\), and it comes as
near as one likes. \(\square\)

The two ladders are two properties of one space. The first says how
large it is, in units of what can be told apart. The second is its
lowest note. They cross where the lowest note, heard in those units, is
exactly one.

Part 3 has a meaning in any dimension. In flat space one can know as
little as one likes about where a thing is. On the leaf one cannot.
However vague a belief about its placement is, it holds at least
\(d + 1\) units of information, one for each direction of the space that
the leaf lies in. For us that is four.

\textbf{After the turn.} Time on the leaf comes from the
Osterwalder--Schrader reconstruction, and the hyperbolic group becomes
the group of de Sitter space {[}W4{]}. A field of mass \(m\) on a leaf
that grows at the rate \(H\) falls off as \(e^{-\Delta Ht}\) with
\(\Delta(d - \Delta) = m^2/H^2\). This is the eigenvalue of Theorem 4
again. The field stops falling smoothly and begins to oscillate at
\(m^2 = \frac{d^2}4H^2\), which is \(\frac94H^2\) for us. Every
cosmologist knows this \(\frac32H\).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{counting-and-the-price-of-a-bit}{%
\subsection{5. Counting, and the price of a
bit}\label{counting-and-the-price-of-a-bit}}

\textbf{Counting.} Let the round leaf have the radius \(a\). Count its
modes under the step, each with its frequency \(\omega\) along the
advance. For each unit of the advance there are ({[}Archive{]}, Remark
34j.11)
\[N = \frac{X^4}{16a} = \frac{\Lambda^4a^3}{16} + \frac{\Lambda^2a}8 + \frac1{16a}, \qquad X^2 = \Lambda^2a^2 + 1. \tag{8}\]
This is the spectral action of Chamseddine and Connes (1997) with a
sharp cutoff. Here the cutoff is a wall that is already there. The
middle term is the Einstein--Hilbert action \(\frac1{16\pi G}\int R\)
with the same \(G = 6\pi/\Lambda^2\). The count is the leaf's free
energy \(F\), and the zero-point sum, which is twice as large in every
term, is its energy \(E\).

A leaf whose entropy is an area and whose temperature goes as \(1/a\)
must have \(E = (d - 1)F\). The zero-point sum divided by the count is
\[\frac{\sqrt\pi\,\Gamma(\frac{d+1}2)}{\Gamma(\frac d2)} = \frac\pi2,\ 2,\ \frac{3\pi}4 \quad\text{at } d = 2, 3, 4. \tag{9}\]

\textbf{Proposition 5 ({[}M5{]}, Theorem 4.2).} \emph{The number (9) is
\(d - 1\) at \(d = 3\) and at no other \(d \ge 2\).}

So only in three dimensions can one count the modes or add up their
energies and get the same gravity {[}S7{]}.

\textbf{The price of a bit.} Strassen's (1988) asymptotic spectrum of
tensors measures how hard tensors are. OpenAI (2026a) placed the indices
of a tensor at points of a Euclidean space, in such a way that a bit
shared by two points costs the distance between them. A bit shared by
all points of a convex body then costs \(V_1\), a fixed multiple of the
body's mean width.

\textbf{Proposition 6 ({[}G2{]}, Theorem 3.2 and Remark 3.6).} \emph{For
a convex leaf in \(E^4\) the price of a bit shared across it is its
energy, \(V_1 = GE\). In \(E^{d+1}\) the energy per shared bit is}
\[\frac{GE}{V_1} = \frac{d(d - 1)\,\kappa_d}{8\pi}, \tag{10}\]
\emph{with \(\kappa_d\) the volume of the unit ball in \(d\) dimensions.
This is \(\frac14, 1, \frac{3\pi}4\) at \(d = 2, 3, 4\), and it is one
at no other \(d\).}

\emph{Proof of the last clause.} \(\kappa_d\) is a rational number times
\(\pi^{\lfloor d/2\rfloor}\), so for \(d \ge 4\) a power of \(\pi\) is
left over. (At \(d = 18\) the number is \(1.00016\): near, but not
equal.) \(\square\)

This price has a plain meaning on the leaf. It is three quarters of the
leaf's mean hoop, averaged over everyone who looks at it ({[}F1{]},
Theorem 4.7).

\textbf{The star.} The exponent \(\frac94\) of matrix multiplication
comes from three points at the tips of a star with three equal arms. Let
a star have \(d\) arms of lengths \(a_1, \dots, a_d\), with a wire
between every two tips. Let \(L\) be the sum of the arms, and
\(R_{\rm eff} = (\sum1/a_i)^{-1}\) the resistance from the centre to all
tips together, when each arm is a resistor. The least price of a bit
that all tips share is (Zhou 2026; Grenfell 2026)
\[Q = \max_p\,4\sum_ia_ip_i(1 - p_i), \qquad p_i \ge 0, \quad \sum_ip_i = 1. \tag{11}\]

\textbf{Proposition 7 ({[}G2{]}, Proposition 4.2 and Remark 4.3).}
\emph{Put \(q_i = 1 - 2p_i\). Then \(Q\) is the largest value of
\(L - \sum a_iq_i^2\), the length of the star less the power lost by
currents \(q_i\) with the net current \(d - 2\). With one unit of
current, that is with \(d = 3\), \(Q = L - R_{\rm eff}\) for every star.
For equal arms the total wire divided by \(Q\) is \(d^2/4\), and divided
by \(L - R_{\rm eff}\) it is \(d^2/(d + 1)\).}

These are the two ladders of Section 4. The resistance \(R_{\rm eff}\)
is also the least error with which the tips can locate the centre, so
\(d^2/(d + 1)\) is about information here too. And \(d^2/4\) is once
more the largest product of two parts of \(d\). For the lowest note the
parts were the exponents \(p\) and \(d - p\). For the complete graph
they are two groups of corners, and \(p(d - p)\) is the number of wires
between the groups. It is largest for an even split. The exponent of a
complete graph is this number for every \(d\), even when \(d\) is odd
and one corner has to be shared half and half (Zhou 2026, Theorem 1.8).

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{five-quantities-that-are-one}{%
\subsection{6. Five quantities that are
one}\label{five-quantities-that-are-one}}

Every section above found a quantity that can be computed in any
dimension and is one at \(d = 3\).

Each one says that two things which are different in general are the
same in three dimensions. The leaf's shape and its measure run out
together. The scale of its placements is their lowest note. Its count is
its free energy. Its energy is the price of a bit. Its tensor rate is an
electrical one.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.4019}}
  >{\centering\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.0841}}
  >{\centering\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.0841}}
  >{\centering\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.0841}}
  >{\centering\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.0841}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 10\tabcolsep) * \real{0.2617}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
quantity
\end{minipage} & \begin{minipage}[b]{\linewidth}\centering
\(d = 2\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\centering
\(d = 3\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\centering
\(d = 4\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\centering
\(d = 5\)
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
any \(d\)
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
shape's ceiling over measure's & \(3/16\) & 1 & \(125/48\) & \(21/4\) &
\((2d - 3)(d + 1)^2/48\) \\
lowest note of the placements & \(3/4\) & 1 & \(5/4\) & \(3/2\) &
\((d + 1)/4\) \\
energy to count, over \(d - 1\) & \(\pi/2\) & 1 & \(\pi/4\) & \(2/3\) &
(9) over \(d - 1\) \\
energy per shared bit & \(1/4\) & 1 & \(3\pi/4\) & \(4\pi/3\) &
\(d(d - 1)\kappa_d/8\pi\) \\
current through the star & 0 & 1 & 2 & 3 & \(d - 2\) \\
\end{longtable}

\includegraphics{F7_figure1.png}

\textbf{Figure 1.} \emph{Left:} the two ladders and their one crossing.
\emph{Right:} the five quantities of the table.

They are not all independent as calculations. The first and the third
use the same modes. But the second needs no wall and no gravity, and the
last needs no leaf at all. That tensors should pick out the dimension of
space is the most surprising of the five. The link that is proved is the
fourth: the price in OpenAI's geometry is the energy of the leaf.

Where the pieces fit, the number that they fit at is \(\frac94\). It is
the square of \(\frac32\) because \(d/2\) is where two parts of \(d\)
have their largest product, and it is \(9/4\) because the leaf lies in a
space of four dimensions. The algebra behind much of this is one fact: a
leaf of \(d\) dimensions has as many ways to tilt as to turn,
\(d = \frac12d(d - 1)\), only at \(d = 3\) {[}S7{]}. Whether that one
fact gives all five is a question for another paper.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{what-would-show-it-wrong}{%
\subsection{7. What would show it
wrong}\label{what-would-show-it-wrong}}

\begin{itemize}
\tightlist
\item
  \textbf{Newton's constant that depends on what matter there is.} Only
  the leaf's own ripples make \(G\) {[}W1{]}. If other fields added to
  it at the wall, \(\sigma G^2\) would not be \(\frac94\).
\item
  \textbf{A soft wall.} Any sign that the finest scale of space fades
  out gradually. Theorems 1 and 2 leave only the step at \(\frac94\).
  For the same Newton's constant, every softer wall gives the leaf a
  stiffness above this, and a leaf with more stiffness carries more
  density before its measure fails.
\item
  \textbf{An error in the exponent of matrix multiplication}, or in the
  price of a shared bit, would remove the fourth route. The other three
  do not need it.
\end{itemize}

\textbf{Limits.} The three dimensions of the leaf are observed. This
paper shows what is special about them and does not derive them. Three
more points bound what is claimed.

\begin{itemize}
\tightlist
\item
  Part 4 of Theorem 2 asks for a positive stiffness at every point. The
  measure itself needs less: a positive stiffness for every mode under
  the wall {[}W6{]}.
\item
  In \(d\) dimensions we take the same theory: one field, one wall,
  Einstein's equation for a leaf at rest.
\item
  The tensor results are other people's theorems. We use them as they
  are stated.
\end{itemize}

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{appendix-v.-verification}{%
\subsection{Appendix V. Verification}\label{appendix-v.-verification}}

Every script runs alone under \texttt{python3\ -I};
\texttt{RUN\_LOG.txt} is the output of the final run.

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.4615}}
  >{\raggedright\arraybackslash}p{(\columnwidth - 2\tabcolsep) * \real{0.5385}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
result
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
checks
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
Theorem 1, (1) and (2) & \texttt{f7\_checks} P1, C1; test 312 P1, P2;
test 611 \\
(3) and rationality & test 3046 P3; {[}S7{]} \\
the stiffness does not gravitate & test 653 \\
Theorem 2 & \texttt{f7\_checks} P2, P3, P4, P5, C2 \\
Proposition 3 & \texttt{f7\_checks} P6; test 312 P6 \\
Theorem 4 and the turn & \texttt{f7\_checks} P7, P8, P9, C3 \\
(8) and Proposition 5 & test 659; test 3046 P4; \texttt{f7\_checks}
P10 \\
Proposition 6, the hoop & tests 683, 684; \texttt{f7\_checks} P11,
P14 \\
Proposition 7, the even split & tests 651, 688; \texttt{f7\_checks} P12,
P13 \\
Section 6 & \texttt{f7\_checks} P2, P7, P10, P11, P12;
\texttt{f7\_figure} F1 \\
\end{longtable}

Tests 312, 611, 651, 653, 659, 683, 684, 688 and 3046 also hold checks
for other papers.

\textbf{Use of AI systems.} The programme is the author's. Google's
Gemini wrote the first draft of this paper and test 3046. Anthropic's
Claude wrote the other scripts. Claude checked the draft against its
sources and scripts and against the deposited papers, found Theorems 2
and 4 and the table of Section 6, and rewrote the text. The exponent of
matrix multiplication and the prices of shared bits are results of
OpenAI's systems and of the authors cited. Every claim is checked by a
script here or in a cited bundle, or is a cited result. All errors
remain the author's.

\begin{center}\rule{0.5\linewidth}{0.5pt}\end{center}

\hypertarget{references}{%
\subsection{References}\label{references}}

\begin{itemize}
\tightlist
\item
  A. H. Chamseddine and A. Connes, \emph{The spectral action principle},
  Commun. Math. Phys. 186 (1997) 731--750.
\item
  M. Grenfell, \emph{Shared-label prices in the asymptotic spectrum of
  tensors}, Hexagon 2612.03435 (2026).
\item
  S. Kato and P. McCullagh, \emph{Some properties of a Cauchy family on
  the sphere derived from the Möbius transformations}, Bernoulli 26
  (2020) 3224--3248.
\item
  E. H. Lieb and M. Loss, \emph{Analysis}, 2nd ed., Theorem 1.14
  (American Mathematical Society, 2001).
\item
  P. McCullagh, \emph{Möbius transformation and Cauchy parameter
  estimation}, Ann. Statist. 24 (1996) 787--808.
\item
  H. P. McKean, \emph{An upper bound to the spectrum of \(\Delta\) on a
  manifold of negative curvature}, J. Differential Geom. 4 (1970)
  359--366.
\item
  OpenAI (2026a), \emph{Euclidean geometry in the asymptotic spectrum of
  tensors}, preprint, at github.com/openai/math.
\item
  OpenAI (2026b), \emph{The matrix multiplication exponent is nine
  fourths}, preprint, at github.com/openai/math.
\item
  S. Pokutta, \emph{Exact asymptotic rank of complete-graph tensors at
  every order}, Lemmata 2611.00022 (2026).
\item
  V. Strassen, \emph{The asymptotic spectrum of tensors}, J. Reine
  Angew. Math. 384 (1988) 102--152.
\item
  H. Zhou, \emph{Asymptotic spectral geometry and the complexity of
  tensors}, arXiv:2611.38525 (2026).
\end{itemize}

\textbf{Companion papers.} By the same author (2026), deposited at
Zenodo unless marked:

\begin{itemize}
\tightlist
\item
  {[}Archive{]} \emph{Kinematic Selection research archive}: the
  derivation and its test suite. Concept DOI
  \href{https://doi.org/10.5281/zenodo.21264118}{10.5281/zenodo.21264118}.
\item
  {[}F1{]} \emph{The turn, the edge and the two sides of a leaf: time's
  arrow, heat, horizons, gravity, a black hole's life and Born's rule in
  flat four-space}. Concept DOI
  \href{https://doi.org/10.5281/zenodo.25722577}{10.5281/zenodo.25722577}.
\item
  {[}F6{]} \emph{No singularity anywhere: one wall, and the four places
  where general relativity breaks down}. Concept DOI
  \href{https://doi.org/10.5281/zenodo.25722581}{10.5281/zenodo.25722581}.
\item
  {[}G2{]} \emph{The price of a shared bit is the energy of a
  hypersurface: Euclidean tensor prices and the Steiner ladder in four
  dimensions}. Concept DOI
  \href{https://doi.org/10.5281/zenodo.25300589}{10.5281/zenodo.25300589}.
\item
  {[}M5{]} \emph{The conformal Fisher ladder \(d^2/(d+1)\): spherical
  Cauchy families, \(d\)-leg tripod extrema, spectral bathtub
  inequalities, and characterisations of dimension three}. Concept DOI
  \href{https://doi.org/10.5281/zenodo.25017116}{10.5281/zenodo.25017116}.
\item
  {[}S1{]} \emph{The round three-sphere in flat four-space: one operator
  fixes its Jacobi operator, Branson's conformal powers, the trace of
  the ambient free field and the Fisher metric of its conformal family}.
  Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322817}{10.5281/zenodo.24322817}.
\item
  {[}S6{]} \emph{One sphere in thirteen fields: Branson's operators,
  three involutions, and the coincidences of three dimensions in four}.
  Concept DOI
  \href{https://doi.org/10.5281/zenodo.25304500}{10.5281/zenodo.25304500}.
\item
  {[}S7{]} \emph{As many ways to tilt as to turn: what only three
  dimensions in four can do}. Concept DOI
  \href{https://doi.org/10.5281/zenodo.25583135}{10.5281/zenodo.25583135}.
\item
  {[}W1{]} \emph{Induced gravity from one field and one wall: Newton's
  constant, the tension and the least stiffness on a stack of round
  three-spheres}. Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322831}{10.5281/zenodo.24322831}.
\item
  {[}W4{]} \emph{Time from reconstruction: a timeless flat four-space,
  one advancing hypersurface, and the Lorentzian world it reconstructs}.
  Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322833}{10.5281/zenodo.24322833}.
\item
  {[}W5{]} \emph{A closed universe with a tension: what a flat
  four-space base excludes in cosmology, and where the data stand in
  November 2026}. Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322835}{10.5281/zenodo.24322835}.
\item
  {[}W6{]} \emph{Censorship from a causal ceiling: no singularity forms,
  and the maximal density is never visible}. Concept DOI
  \href{https://doi.org/10.5281/zenodo.24322839}{10.5281/zenodo.24322839}.
\end{itemize}

\end{document}